\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Finite ground-state identification with diagonal controls and Berry curvature},pdfauthor={Mark Gladden},pdfsubject={C166 / MX007-10, research manuscript}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Wron}{Wr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\Impart}{Im}
\DeclareMathOperator{\Repart}{Re}
\DeclareMathOperator{\cond}{cond}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\conjpoly}[1]{\widetilde{#1}}
\newcommand{\cclass}{\mathcal C}
\newcommand{\obs}{\mathcal E}
\title{Finite ground-state identification with diagonal controls\\and Berry curvature}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{5 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Real diagonal controls cannot distinguish a Hermitian matrix from its complex conjugate through spectral observations alone. We show that signed ground-state Berry curvature resolves this obstruction when one labeled reference vector is cyclic. For known dimension $n\ge3$, two suitable offsets per reference--site pair, $2n-1$ ground energies per offset, and $2n-5$ signed curvatures on one offset determine the matrix modulo diagonal unitary gauge, even among competitors not assumed cyclic. The proof recovers spectral polynomials and cofactor phases, then reconstructs the matrix from resolvent moments. An explicit four-site family shows that uniformly regular local ground-energy charts can coexist with conjugate branches whose data approach each other while the matrices remain separated modulo gauge. For a separate bounded four-site class, deterministic observation intervals yield an exact-rational outer cover of all compatible matrices. A single retained box gives a conditional error bound but does not establish feasibility or point uniqueness. The results assume calibrated ground energies and signed curvature; the analytic proofs and numerical certificates are supported by a scoped formal supplement.
\end{abstract}
\vspace{0.6em}]

\section{Introduction}\label{sec:introduction}
We study an unknown complex Hermitian matrix in a known site basis. A fixed reference site can be gated together with any one other site. The inputs are the ground energy and signed Berry curvature as functions of those gates. The aim is to determine all matrix entries up to diagonal unitary gauge from finitely many such observations, without coherent transfer amplitudes, hopping-phase controls or selective excited-state preparation.

The spectral part has a fundamental ambiguity. For every real diagonal $V$, $H+V$ and $\overline H+V$ have the same spectrum. Their nondegenerate equilibrium site densities also agree. On a graph with cycles these matrices need not be related by a diagonal unitary. More generally, a static principal-minor fiber can contain more than a conjugate pair; Al Ahmadieh and Vinzant give a four-variable determinant with three Hermitian representations~\cite[Example 4.8 in the retained preprint]{AlAhmadiehVinzant}.

Burgarth and Ajoy recover reference spectral weights from local Zeeman shifts and reconstruct couplings from moments~\cite[Eqs.~(2)--(3)]{BurgarthAjoy}. Their arbitrary-network construction also permits projectors onto coherent two-site superpositions. We instead use finitely sampled ground branches, diagonal star controls and signed curvature. The curvature can be related to a generalized-force response by Gritsev and Polkovnikov's protocol~\cite{GritsevPolkovnikov}; the preparation and finite-speed assumptions for that relation are kept separate from the exact data model below. Qi and Ranard address a different inverse problem: reconstruction within a specified space of local Hamiltonians from the correlation matrix of one eigenstate~\cite{QiRanard}.

The exact identification result converts signed ground curvature into an oriented cofactor polynomial and then recovers each cofactor up to a constant phase. Derivative-assisted polynomial phase recovery has a precedent in Philipp's work~\cite{Philipp}; Section~\ref{sec:proof} specifies the different polynomial data used here. The construction applies to every cyclic reference, including cofactors with real or repeated zeros. An explicit four-site family then separates local regularity from global stability. Finally, a bounded-error construction in dimension four uses inclusion-preserving exclusion, as in classical set inversion~\cite{JaulinWalter}, to cover all compatible matrices. Retained boxes may contain no solution.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure1_access.pdf}
\caption{The assumed access model, illustrated with four sites. The exact theorem allows any known dimension $n\ge3$ and does not require complete coupling. Only the reference and one selected site are gated in a run. Ground energy $E_i$ and signed curvature $F_{ri}$ are supplied data; the spectral polynomials, resolvent column and moments are reconstructed. Excited-state readout and coherent two-site projectors are not assumed.}\label{fig:access}
\end{figure}

\section{Observation model and exact result}\label{sec:model}
Let $H\in\C^{n\times n}$ be Hermitian in a known labeled basis, and put $P_j=e_je_j^*$. For a fixed reference $r$ and each $i\ne r$, the controls are
\begin{equation}\label{eq:controls}
H_i(x,y)=H+xP_r+yP_i,\qquad x,y\in\R.
\end{equation}
The dimension, labels, absolute energy origin and control amplitudes are known. The equivalence relation is $H\sim UHU^*$ for a diagonal unitary $U$. Without an absolute energy origin, an additional scalar-identity ambiguity remains.

At a simple ground state $\psi$, our connection and curvature conventions are
\begin{equation}\label{eq:berry}
 A_j=\ii\langle\psi,\partial_j\psi\rangle,\qquad
 F_{ri}=-2\Impart\langle\partial_x\psi,\partial_y\psi\rangle.
\end{equation}
This sign is part of the data. With Gritsev and Polkovnikov's generalized-force convention~\cite{GritsevPolkovnikov}, driving $y$ and reading the reference density gives $\delta\langle P_r\rangle=-\hbar F_{ri}\dot y$ to first order; driving $x$ and reading site $i$ gives $\delta\langle P_i\rangle=\hbar F_{ri}\dot x$. Dots denote physical-time derivatives. The gates have energy units, so $F_{ri}$ has inverse-energy-squared units and $\hbar F_{ri}\dot y$ is dimensionless. Their preparation and response assumptions matter. A finite-speed density difference is not automatically an unbiased curvature estimate. We take the geometric curvature $F_{ri}$ itself as exact input here, and deterministic intervals for it in Section~\ref{sec:noisy}.

A vector $e_r$ is \emph{cyclic} if the matrix
\begin{equation}\label{eq:krylovdef}
 K(H)=[e_r,He_r,\ldots,H^{n-1}e_r]
\end{equation}
has full rank. A secondary offset $y$ is \emph{good} for site $i$ if $e_r$ is cyclic for $H+yP_i$.

\begin{theorem}[Finite ground-state identification]\label{thm:exact}
Let $n\ge3$ and let $e_r$ be cyclic for $H$. For every $i\ne r$, choose two distinct good offsets $a_i,b_i$. At each offset observe the ground energies at any $2n-1$ distinct reference settings. On one of those offsets also observe signed ground curvatures at any $2n-5$ distinct settings, together with their ground energies. These data determine $H$ modulo diagonal unitary gauge among all Hermitian matrices of dimension $n$.
\end{theorem}
The competitor need not be assumed cyclic. All sampled grounds of the true matrix are simple by the stated cyclicity. Good offsets exist in every open interval: $\det K(H+yP_i)$ is a polynomial in $y$, nonzero at zero. This is an existence result and admits an exact coprimality check; it is not a uniformly conditioned offset-selection algorithm.

Choosing curvature settings among energy settings gives sufficient scalar counts
\begin{equation}\label{eq:counts}
 N_E=2(n-1)(2n-1),\qquad N_F=(n-1)(2n-5).
\end{equation}
If $y=0$ can be shared across sites, $N_E=n(2n-1)$ suffices. Extra curvature settings require their energies as well. These counts exclude offset discovery and say nothing about optimality, precision bits, shots or runtime. For $n=2$, three distinct rank-one ground energies suffice modulo gauge, without curvature, under the same cyclic-reference condition.

\section{Polynomial reconstruction}\label{sec:proof}
All polynomials below use the spectral variable $z$. Define
\begin{equation}\label{eq:polys}
\begin{aligned}
D&=\det(zI-H),&p_j&=\det(zI-H_{\widehat j}),\\
p_{ri}&=\det(zI-H_{\widehat r\widehat i}),&
q_i&=D-xp_r-yp_i+xyp_{ri}.
\end{aligned}
\end{equation}
A hat deletes the indicated row and column. Each polynomial is monic with its natural degree.

\subsection{Ground branches determine pencils}
\begin{lemma}[Monic-pencil recovery]\label{lem:pencil}
If $A$ is Hermitian and cyclic at $r$, any $2n-1$ distinct reference settings and their ground energies determine the monic pair $D_A,p_A$ in $\det(zI-A-xP_r)=D_A-xp_A$, even against arbitrary monic competitors of the same degrees.
\end{lemma}
\begin{proof}
Cyclicity is equivalent to coprimality of $D_A,p_A$. It implies simple spectrum, positive reference spectral weights and strict interlacing. Root gating preserves the Krylov span. Thus its ground branch obeys $E'(x)=|\langle e_r,\psi(x)\rangle|^2>0$ and $E(x)<\min\spec(A_{\widehat r})$. In particular the observed $z_j=E(x_j)$ are distinct and $p_A(z_j)\ne0$.

Writing $D_A=z^n+\sum_{k=0}^{n-1}d_kz^k$ and $p_A=z^{n-1}+\sum_{k=0}^{n-2}p_kz^k$ gives a square linear system,
\begin{equation}\label{eq:pencil-system}
\sum_{k=0}^{n-1}d_kz_j^k-x_j\sum_{k=0}^{n-2}p_kz_j^k
=x_jz_j^{n-1}-z_j^n.
\end{equation}
A homogeneous solution $(\delta D,\delta p)$ makes $\delta D\,p_A-D_A\delta p$ vanish at all $2n-1$ nodes. Its degree is at most $2n-2$, so it is zero. Coprimality gives $D_A\mid\delta D$; the strict degree bound forces $\delta D=0$, and then $\delta p=0$. An arbitrary competing Hermitian matrix satisfies the same equations at the given energies, even if initially noncyclic. The recovered pair is therefore the same. Since it is coprime, the competitor is cyclic at that offset as well; its sampled grounds are simple.
\end{proof}
At offset $y$, the two recovered polynomials are
\begin{equation}\label{eq:offset}
 D_y=D-yp_i,\qquad p_y=p_r-yp_{ri}.
\end{equation}
Two offsets recover all four polynomials by linear interpolation. This is the ground-branch access reduction of the spectral-marker idea~\cite{BurgarthAjoy}. Other eigenvalues can be inferred from $D$ but are not measured.

\subsection{Cofactor magnitude and oriented phase}
Define the \emph{row} numerator and coefficient conjugation by
\begin{equation}\label{eq:cofactor}
 N_i(z)=D(z)(zI-H)^{-1}_{ri},\qquad
 \conjpoly N_i(z)=\overline{N_i(\overline z)}.
\end{equation}
The signed minor for $N_i$ deletes row $i$ and column $r$, hence both controlled diagonal entries. It is unchanged under both gates and has degree at most $n-2$. The corresponding \emph{column} numerator is $\conjpoly N_i$, not $N_i$.

Jacobi's determinant identity gives
\begin{equation}\label{eq:magnitude}
 M_i=p_rp_i-Dp_{ri}=N_i\conjpoly N_i.
\end{equation}
This is established cofactor/Rayleigh-difference structure~\cite{AlAhmadiehVinzant}. Set
\begin{equation}\label{eq:phase}
 B_i=\frac{\conjpoly N_iN_i'-N_i\conjpoly N_i'}{2\ii}.
\end{equation}
It is real on the real axis and has real coefficients. The top-degree term cancels, giving $\deg B_i\le2n-6$; a constant $N_i$ gives $B_i=0$.

\begin{lemma}[Curvature reads the phase polynomial]\label{lem:curvature}
At a simple eigenvalue $z$ of $H_i(x,y)$, with the convention in \eqref{eq:berry},
\begin{equation}\label{eq:curvature}
 F_{ri}(z;x,y)=\frac{q_{i,z}B_i'-q_{i,zz}B_i}{q_{i,z}^{\,3}}.
\end{equation}
All $z$ derivatives hold $x,y$ fixed.
\end{lemma}
\begin{proof}
Write the cross-resolvent as $N_i/q_i$. At its simple pole $z=\lambda$ the residue is $a=N_i(\lambda)/q_{i,z}(\lambda)$. The derivative of the regular part is
\begin{equation}\label{eq:regularpart}
\frac{N_i''}{2q_{i,z}}-\frac{N_i'q_{i,zz}}{2q_{i,z}^2}
+N_i\left(\frac{q_{i,zz}^2}{4q_{i,z}^3}-\frac{q_{i,zzz}}{6q_{i,z}^2}\right).
\end{equation}
The spectral expansion identifies this with $-\sum_{m\ne0}a_m/(\lambda-\lambda_m)^2$, where $a_m=\langle r|\psi_m\rangle\langle\psi_m|i\rangle$. Substituting it into $F_{ri}=-2\Impart[\overline a\sum_{m\ne0}a_m/(\lambda-\lambda_m)^2]$ gives \eqref{eq:curvature}; the bracket multiplying $N_i$ is real. This is a theoretical spectral identity, not additional experimental access.
\end{proof}

\subsection{Interpolation on the lower ground branch}
On one good offset, suppress the index and put
\begin{equation}\label{eq:w}
 W=D_y'p_y-D_yp_y'.
\end{equation}
At a ground node, $x=D_y(z)/p_y(z)$ and $q_z=W/p_y$, $q_{zz}=W'/p_y$. Consequently
\begin{equation}\label{eq:horizontal}
 F_{ri}(x,y)=\frac{p_y(z)^2}{W(z)}\left(\frac{B_i(z)}{W(z)}\right)'.
\end{equation}
Differentiating $x$ along the branch when computing $q_{zz}$ would be incorrect.

\begin{lemma}[Lower-band interpolation]\label{lem:chebyshev}
On a good offset, any $2n-5$ distinct ground nodes determine a polynomial $B$ of degree at most $2n-6$ from \eqref{eq:horizontal}.
\end{lemma}
\begin{proof}
Let $\mu_1<\cdots<\mu_{n-1}$ be the eigenvalues of the reference-deleted matrix. Cyclicity forces them to be distinct and their couplings $c_j$ to be positive: a repeated deleted eigenvalue or a zero coupling would give a root-dark eigenvector. The Schur complement gives
\begin{equation}\label{eq:schur}
\begin{aligned}
\frac{D_y}{p_y}&=z-\alpha-\sum_j\frac{c_j}{z-\mu_j},\\
W&=\prod_j(z-\mu_j)^2+
\sum_jc_j\prod_{k\ne j}(z-\mu_k)^2.
\end{aligned}
\end{equation}
For $z<\mu_1$, let $t=\mu_1-z>0$. Each summand is a polynomial in $t$ with nonnegative coefficients, and the first has degree $2n-2$. Therefore $(-1)^\ell W^{(\ell)}(z)>0$ for $0\le\ell\le2n-2$.

For $u_k=(z^k/W)'$, a direct Wronskian identity is
\begin{equation}\label{eq:wronskian}
\Wron(u_0,\ldots,u_{\ell-1})=
(-1)^\ell\left(\prod_{j=0}^{\ell-1}j!\right)
\frac{W^{(\ell)}}{W^{\ell+1}}.
\end{equation}
To prove it, prepend $1$ to $1/W,z/W,\ldots,z^{\ell-1}/W$ and expand the first column. Multiplying all functions by $W$ multiplies this Wronskian by $W^{\ell+1}$, leaving $\Wron(W,1,z,\ldots,z^{\ell-1})$. Move $W$ to the last column and expand. All prefix Wronskians are nonzero.

The classical complete Chebyshev criterion~\cite{NovaesTorregrosa} now bounds the zeros of a nonzero combination of $u_0,\ldots,u_d$ by $d$, where $d=2n-6$. A direct induction is retained in Appendix~\ref{app:chebyshev}. Since $p_y^2/W$ is nonzero, any $d+1$ distinct ground nodes give an invertible evaluation map.
\end{proof}
Thus the node count is not a generic-rank conjecture. It is sufficient in the ambient polynomial space for $B$, not a minimality theorem for physically constrained matrices.

\subsection{Anchored recovery and realization}
\begin{lemma}[Universal-degree cofactor kernel]\label{lem:kernel}
For a nonzero complex polynomial $N$, let $M=N\conjpoly N$ and $B=(\conjpoly NN'-N\conjpoly N')/(2\ii)$. The polynomial solutions of
\begin{equation}\label{eq:ode}
 2MQ'-(M'+2\ii B)Q=0
\end{equation}
are precisely the constant multiples of $N$.
\end{lemma}
\begin{proof}
The identity $M'+2\ii B=2\conjpoly NN'$ reduces \eqref{eq:ode} to $2\conjpoly N(NQ'-N'Q)=0$. The polynomial ring is an integral domain, so $NQ'-N'Q=0$. In characteristic zero the rational function $Q/N$ has zero derivative only if constant. No division at a zero of $N$ is used.
\end{proof}
Philipp proves phase recovery from unit-circle magnitudes of a polynomial and its derivative, and his proof uses the implication $p'q-q'p=0\Rightarrow p/q=\mathrm{constant}$~\cite[Theorem~1.1 and its proof, pp.~2--4 of the retained preprint]{Philipp}. Here the real-axis magnitude polynomial $M$ and the signed polynomial $B$ are recovered from diagonal-gate observations, so the coefficient equation \eqref{eq:ode} is known directly. The experimental inputs and their sampling counts differ from Philipp's $4N-4$ intensity measurements.

Cyclicity makes every $N_i$ nonzero: otherwise $e_i$ would be orthogonal to the entire root Krylov span. Choose one real $z_*$ avoiding all their finitely many real zeros. The linear coefficient system \eqref{eq:ode}, imposed on \emph{all} polynomials of degree at most $n-2$, with
\begin{equation}\label{eq:anchor}
 Q_i(z_*)=\sqrt{M_i(z_*)}>0,
\end{equation}
has full column rank and uniquely fixes each phase. These phases are independent allowed site gauges. The construction covers constant, repeated-root, real-root and conjugate-common-root cofactors without numerical degree detection. A zero anchor would not give uniqueness.

Use the recovered \emph{column} entries $G_{ir}=\conjpoly N_i/D$ and $G_{rr}=p_r/D$. Their Laurent expansions give $v_k=H^ke_r$. The final realization is
\begin{equation}\label{eq:realize}
 H=[v_1,\ldots,v_n][v_0,\ldots,v_{n-1}]^{-1}.
\end{equation}
This is moment/Krylov reconstruction, with the spectral-marker precedent credited to Burgarth and Ajoy~\cite{BurgarthAjoy}. Every same-data competitor supplies the same monic pencils, then the same $M_i,B_i$, anchored columns and moments. Its Krylov matrix equals the invertible recovered matrix. This proves Theorem~\ref{thm:exact} without assuming competitor cyclicity.

\begin{corollary}[Instance-dependent local inverse]\label{cor:local}
At each fixed cyclic instance, fixed good design and nonzero anchor, the construction admits a local real-analytic, Hermitian-valued decoder that equals the chosen gauge representative on the nearby physical-data image.
\end{corollary}
For off-model data, project polynomial products to their known degree bounds, average repeated $D,p_r$ estimates, and solve the anchored full-column-rank systems by least squares. Polynomial operations, positive square roots and the required matrix inverses are analytic nearby. The raw realization $A$ in \eqref{eq:realize} need not be Hermitian off model; apply $A\mapsto(A+A^*)/2$. This real-linear projection fixes every exact Hermitian target and cannot increase its Frobenius error. Off-model outputs need not fit the data. The neighborhood and constants depend on the instance and design. A small residual alone does not certify that the truth lies in that neighborhood.

\section{Local regularity and global collision}\label{sec:collision}
Fix $t=1$, $g=1/2$ in
\begin{equation}\label{eq:family}
 H_\varepsilon(t,g)=
 \begin{pmatrix}
 0&t&t&t\\ t&\varepsilon&\ii g&-\ii g\\
 t&-\ii g&0&\ii g\\ t&\ii g&-\ii g&0
 \end{pmatrix}.
\end{equation}
The reference is $0$. Its Krylov determinant is $-2\ii\varepsilon^2gt^3$, so it is cyclic whenever $\varepsilon\ne0$. At zero, its root cyclic space has dimension two.

\begin{theorem}[Regular branches with no uniform global inverse]\label{thm:collision}
For $0<\varepsilon$ sufficiently small, $H_\varepsilon$ and $\overline H_\varepsilon$ have fixed nonzero edge magnitudes, bounded norms, uniformly positive gaps on a fixed small star-gate box, and a common positive local ground-energy Jacobian margin for a fixed finite design. Nevertheless their gated spectra agree exactly, their signed curvatures differ by $O(\varepsilon)$ uniformly on that box, and
\begin{equation}\label{eq:separation}
 \inf_{U\ \mathrm{diagonal\ unitary}}
 \max_{j,k}|(UH_\varepsilon U^*)_{jk}
                 -(\overline H_\varepsilon)_{jk}|\ge\tfrac12.
\end{equation}
Hence no inverse modulus tending to zero with data error holds uniformly on this cyclic family, even with a fixed positive local physical Jacobian margin.
\end{theorem}
\begin{proof}
Real diagonal gating commutes with conjugation at the spectral level. The phase polynomials are
\begin{equation}\label{eq:b-family}
 B_1=0,\qquad B_2=-\varepsilon gt^2(2z-\varepsilon),\qquad B_3=-B_2.
\end{equation}
At $\varepsilon=0$, all signed star curvatures vanish wherever simple. The ungated eigenvalues are $\pm\sqrt3,\pm\sqrt3/2$. For $|\varepsilon|,|x|,|y|\le1/20$, the diagonal perturbation has norm at most $1/10$, giving gaps at least $\sqrt3/2-1/5>0$. Equation~\eqref{eq:curvature} therefore gives a uniform $O(|\varepsilon|)$ curvature bound on this compact box.

The gauge-invariant triangle products are $\ii/2$ and $-\ii/2$. Telescoping their difference through three edge discrepancies bounds its magnitude $1$ by twice the maximum entry discrepancy, proving \eqref{eq:separation}.

For local regularity, use the positive-root gauge with coordinates
\begin{equation}\label{eq:coordinates}
 (d_0,d_1,d_2,d_3,a,b,c,u,\alpha,v,\beta,w,\chi),
\end{equation}
where the root edges are $a,b,c>0$ and exterior entries are $u+\ii\alpha,v+\ii\beta,w+\ii\chi$. Let $S$ contain all four singleton minors, all six pair minors and the three root-containing triple minors, in lexicographic order. At $H_0(t,g)$, direct block-triangular differentiation gives
\begin{equation}\label{eq:minor-jacobian}
 \det DS=-512g^3t^9\ne0.
\end{equation}
Singletons recover diagonals, pairs recover squared edge magnitudes, and root triples recover exterior real parts with coefficients $2ab,2ac,2bc$.

At $H_0+yP_i$, the root Krylov determinant is $-2\ii y^2gt^3$. Two distinct nonzero offsets per site and seven reference settings per offset give 42 ground energies from which the star polynomials and all principal minors are recovered analytically (Appendix~\ref{app:minors}). Hence $S=R\circ\obs$ locally and $DS=DR\,D\obs$ forces $\rank D\obs=13$. This applies at both conjugate limits. Fix the small design $x=k/60$, $k=-3,\ldots,3$, and $y\in\{1/40,1/20\}$. Continuity gives a common positive Jacobian margin and fixed same-branch neighborhoods. Appendix~\ref{app:local} gives the explicit local argument. The two global branches still collide in data space.
\end{proof}

Local and global stability are also distinguished in phase retrieval, where Cheng et al. study how measurement connectivity controls stability~\cite{ChengEtAl}. Our nonlinear Hamiltonian map is outside that frame-based setting. Moreover, an ill-conditioned Krylov reconstruction need not imply an ill-conditioned local inverse for the physical observations. For this family,
\begin{equation}\label{eq:krylov-asymptotic}
 \cond_2K(H_\varepsilon)=\frac{\sqrt{600}}{|\varepsilon|}+O(1),
\end{equation}
while the physical ground-energy Jacobian stays regular. The zero-gate signed-curvature separation is
\begin{equation}\label{eq:curvature-slope}
 |F_{02}(H_\varepsilon)-F_{02}(\overline H_\varepsilon)|
 =\frac{128}{729}|\varepsilon|+O(\varepsilon^2).
\end{equation}
Appendix~\ref{app:asymptotic} derives both leading coefficients. Figure~\ref{fig:collision} plots the curvature separation, Krylov condition number and energy Jacobian separately. Its Jacobian panel uses the wider gate design of \eqref{eq:design}. The analytic rank argument applies to both designs, since their two nonzero offsets are good and their seven reference settings are distinct. The stated small-box gap estimate and the local bound in Appendix~\ref{app:local} use only the smaller design fixed in the proof; the plotted singular values do not supply their constants.

\begin{figure*}[tb]
\centering\includegraphics[width=\textwidth]{figure2_collision.pdf}
\caption{Three distinct quantities for the four-site family. (a) Zero-gate conjugate curvature separation, which tends to zero although the matrices remain separated modulo gauge, with the leading guide $(128/729)\varepsilon$. (b) Baseline Krylov condition number with the leading guide $\sqrt{600}/\varepsilon$. (c) Minimum singular value of the 42-ground-energy Jacobian for $x=k/3$, $y\in\{1/5,2/5\}$ in Frobenius-orthonormal positive-root coordinates. This is the wider design of \eqref{eq:design}, not the small-box design used in Theorem~\ref{thm:collision}'s proof. The dashed horizontal line is the computed value at $\varepsilon=0$. Points are retained high-precision calculations, not outward-rounded bounds. The asymptotic coefficients and rank positivity for both designs are analytic. The small-box gap estimate and Appendix~\ref{app:local}'s local bound refer only to the smaller design; the plotted decimals are not certified constants for those bounds. Energies use a fixed calibrated unit, and curvature has inverse-energy-squared units.}\label{fig:collision}
\end{figure*}

For this family only, the static fiber consists of two gauge classes. In positive-root gauge the eight exterior sign choices have full determinant $g^2t^2(s_1-s_2+s_3)^2$; only $(+,-,+)$ and $(-,+,-)$ give $9g^2t^2$. This is also an application of established no-cut principal-minor theory: Al Ahmadieh's ``diagonal equivalence'' includes similarity to a transpose~\cite[Theorem 4.1 in the retained preprint]{AlAhmadieh}, with the no-cut implication attributed there to Loewy. On connected Hermitian support, diagonal similarity reduces to diagonal-unitary gauge after removing a common modulus, while transposition is conjugation. We do not claim new general fiber theory or assume a two-branch fiber in the noisy construction.

\section{A bounded four-site noisy outer cover}\label{sec:noisy}
This section has different hypotheses and a one-sided output. Define $\cclass$ to contain all labeled Hermitian $4\times4$ matrices with
\begin{equation}\label{eq:class}
 \norm H_2\le3,\qquad |H_{01}|,|H_{02}|,|H_{03}|\ge\tfrac12,
\end{equation}
and a simple zero-gate ground, so $F_{02}(0,0)$ is defined. There is no cyclicity, support, exterior-sign, positive-radical or near-template promise. Nonzero root edges admit the unique positive-root representative $\Gamma(H)$, up to an irrelevant global phase.

Inputs are 42 ground-energy intervals $[z_j-\eta_j,z_j+\eta_j]$ at
\begin{equation}\label{eq:design}
 i=1,2,3,\quad y\in\{1/5,2/5\},\quad x=k/3,\ -3\le k\le3,
\end{equation}
and one signed zero-gate curvature interval $J_F$. The finite input contract requires rational centers $z_j$, nonnegative rational budgets $\eta_j$, and rational endpoints of $J_F$; other supplied bounds must first be enlarged outward to this format. Let $\mathcal S$ be every $H\in\cclass$ whose \emph{actual} ground data lie in those intervals.

\begin{theorem}[Sound outer enclosure]\label{thm:cover}
The interval construction below returns retained positive-root coordinate boxes $X_1,\ldots,X_s$, or a conservative full-prior cover, such that
\begin{equation}\label{eq:coverage}
 \Gamma(\mathcal S)\subseteq\bigcup_{\nu=1}^s X_\nu.
\end{equation}
If precisely one box $X$ remains, its rational midpoint $C_X$ and Frobenius radius $r_X$ satisfy
\begin{equation}\label{eq:conditional-error}
 \norm{\Gamma(H)-C_X}_F\le r_X\quad\text{for every }H\in\mathcal S.
\end{equation}
This is a conditional error statement. A retained box need not contain a feasible point, and $C_X$ need not fit the observations. One box proves neither existence nor point uniqueness. If the cover is empty, $\mathcal S$ is empty within the declared class.
\end{theorem}
The inclusion proof concerns this finite rational construction and its stated conservative fallbacks; it is not a total-service guarantee for arbitrary serialized or floating-point inputs or unanticipated runtime failures. The exclusion rule follows bounded-error set inversion: a box is discarded only when an enclosure of its image is disjoint from the allowed data~\cite[Section~5.1]{JaulinWalter}. We use that inclusion principle, not their subdivision or convergence theorem. Brunel and Urschel prove quantitative recovery from approximate principal minors, up to principal-minor equivalence, for a real magnitude-symmetric class under explicit separation assumptions~\cite[Section~5.3 and Theorem~3]{BrunelUrschel}. Here the unknowns are complex Hermitian matrices, and minor intervals must first be enclosed from ground-root residuals. No general-dimension efficiency theorem follows.

\subsection{A shared system for all principal minors}
Let $m_S=\det H[S]$ for nonempty $S\subseteq\{0,1,2,3\}$, and $m_\varnothing=1$. For $v=xe_0+ye_i$, diagonal multilinearity gives
\begin{equation}\label{eq:minor-expansion}
 q(z;v)=\sum_{S\subseteq\{0,1,2,3\}}(-1)^{|S|}m_S
                  \prod_{k\notin S}(z-v_k).
\end{equation}
At reported centers this is $Am-b$, a 42-vector with the \emph{same} 15 minors in every row. The norm prior gives $|m_S|\le p_S:=3^{|S|}$. For any rational $15\times42$ proposal $R$, put $\widehat m=Rb$ and $T=I-RA$. The exact identity
\begin{equation}\label{eq:defect}
 m-\widehat m=Tm+R(Am-b)
\end{equation}
yields the componentwise enclosure
\begin{equation}\label{eq:linear-cover}
 |m-\widehat m|\le |T|p+|R|r
 \quad\text{if}\quad |Am-b|\le r.
\end{equation}
No numerical inverse or rank assertion is trusted. A high-precision least-squares calculation proposes $R$; its entire rational defect is paid for. A poor proposal weakens the cover. Failure to validate a step returns an inconclusive prior cover.

If $|z_j-E_j|\le\eta_j$, all four gated eigenvalues have magnitude at most $M_j=3+|x_j|+|y_j|$. Factoring the determinant around the actual ground root gives
\begin{equation}\label{eq:root-residual}
 |q(z_j;v_j)|\le\eta_j(|z_j|+M_j)^3.
\end{equation}
This requires neither a simple sampled ground nor measured excited levels. Once a minor box $P$ is known, the mean-value bound improves the residual to
\begin{equation}\label{eq:contraction}
 r_j=\eta_j\sup_{\substack{|t-z_j|\le\eta_j\\m\in P}}|\partial_zq(t;v_j)|.
\end{equation}
Interval evaluation and intersection with \eqref{eq:linear-cover} preserve every feasible minor vector by induction. The implementation performs four contractions after the initial enclosure, not a convergent iteration theorem. Energy constraints are determinant-root relaxations and can admit nonground roots; this enlarges the cover safely.

\subsection{Eight exhaustive signed-root charts}
Set $d_i=m_{\{i\}}$ and $\rho_{ij}^2=d_id_j-m_{\{i,j\}}$. Intersect root-edge squares with $[1/4,9]$ and enclose positive square roots. For exterior $i<j$, the exact root-triple identity is
\begin{equation}\label{eq:root-triple}
\begin{aligned}
 u_{ij}={}&\bigl(m_{\{0,i,j\}}-d_0d_id_j+d_0\rho_{ij}^2\\
 &\hspace{1.5em}+d_i\rho_{0j}^2+d_j\rho_{0i}^2\bigr)
 /(2\rho_{0i}\rho_{0j}),\\
 (\Impart H_{ij})^2={}&\rho_{ij}^2-u_{ij}^2.
\end{aligned}
\end{equation}
Root denominators are bounded away from zero by the prior. Intersect squared imaginary intervals with $[0,9]$ and retain both signs of each square root. The $2^3$ sign labels cover every positive-root representative. Zero radicals are allowed and can duplicate labels. No binary-fiber theorem or sign supplied by a fit is used.

Interval-evaluate every principal determinant on each box. A box can be removed when one determinant interval is disjoint from its globally recovered minor interval. Dependency overestimation can retain false positives, but cannot remove a feasible point.

\subsection{Ground ordering before rejection}
For a box $X$, let $C_X$ be its rational midpoint and define
\begin{equation}\label{eq:row-radius}
 r_{\rm op}=\max_i\sum_j
  \bigl(\operatorname{rad}\Repart X_{ij}+\operatorname{rad}\Impart X_{ij}\bigr).
\end{equation}
Hermiticity gives $\norm{H-C_X}_2\le r_{\rm op}$ for all $H\in X$. Isolate the exact rational center polynomial's ordered roots. If $I_0,I_1$ enclose its lowest two roots, Weyl's inequality gives
\begin{equation}\label{eq:weyl}
\begin{aligned}
 E_0(H)&\in[\inf I_0-r_{\rm op},\sup I_0+r_{\rm op}],\\
 \operatorname{gap}(H)&\ge\inf I_1-\sup I_0-2r_{\rm op}.
\end{aligned}
\end{equation}
A nonpositive gap lower bound requires retention without curvature exclusion. The same holds if the enclosure of $D'$ crosses zero. Otherwise evaluate \eqref{eq:curvature} for the row cofactor $N_{02}$ over the \emph{entire} box and the ground interval in \eqref{eq:weyl}. Reject only if this whole curvature image is disjoint from $J_F$. Computing center roots does not add experimental excited-state access.

Finally,
\begin{equation}\label{eq:frobenius}
 r_X^2=\sum_{i,j}\left[(\operatorname{rad}\Repart X_{ij})^2+
                         (\operatorname{rad}\Impart X_{ij})^2\right]
\end{equation}
counts both off-diagonal entries. A rational upward square-root bound gives \eqref{eq:conditional-error}. Any two feasible representatives in a sole box are at most $2r_X$ apart. Every preceding stage preserved all feasible points, proving Theorem~\ref{thm:cover}. Multiple labels need not represent distinct feasible components.

\section{Numerical certificates and unresolved branches}\label{sec:certificates}
The preserved computations use rational observation centers and deterministic budgets. They are synthetic mathematical controls, not laboratory experiments or statistical success estimates. Exact root-bracketing and rationalization allowances are included in the stored intervals. Table~\ref{tab:certificates} reports conservative upward decimal bounds.

\begin{table}[tb]
\centering\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$\varepsilon$ & $\eta_E$ & $\eta_F$ & Boxes & $r_X$ below\\
\midrule
$1/20$ & $10^{-8}$ & $10^{-6}$ & 1 & $2.39\,10^{-4}$\\
$1/100$ & $10^{-8}$ & $10^{-6}$ & 1 & $2.36\,10^{-4}$\\
$10^{-6}$ & $10^{-12}$ & $10^{-9}$ & 1 & $2.35\,10^{-8}$\\
$10^{-6}$ & $10^{-8}$ & $10^{-9}$ & 2 & $2.35\,10^{-4}$\\
$0$ & $10^{-12}$ & $10^{-9}$ & 2 & $2.35\,10^{-8}$\\
\bottomrule
\end{tabular}
\caption{Single-report records for \eqref{eq:family}. Budgets show their principal decimal terms; exact saved budgets include tiny rationalization allowances. ``Boxes'' counts retained sign labels, not proved solutions. With two boxes the radius applies separately to each midpoint and does not certify a selected branch. These are not the uniform-region radii in \eqref{eq:uniform-radii}.}\label{tab:certificates}
\end{table}

At $\varepsilon=1/20$ and $1/100$, six labels fail determinant constraints and one fails whole-box curvature, leaving $(+,-,+)$. At $\varepsilon=10^{-6}$ with energy budget $10^{-8}$, both conjugate labels survive. At the exact-dark point $\varepsilon=0$, both true branches remain indistinguishable. A method forced to select one would be unsound.

\subsection{A fixed certificate covers a region of reports}
Write $f_E(H)$ for the 42-vector and $F(H)=F_{02}(H;0,0)$. For $e\in\{1/20,1/100\}$, define
\begin{equation}\label{eq:report-region}
\begin{aligned}
\mathcal U_e=\{y:\ &|y_{E,j}-f_{E,j}(H_e)|\le10^{-8}\ \forall j,\\
                  &|y_F-F(H_e)|\le10^{-6}\}.
\end{aligned}
\end{equation}
For \emph{every} report $y\in\mathcal U_e$ and \emph{every} $H\in\cclass$ fitting $y$ within the same budgets, the triangle inequality places $H$ within doubled nominal data budgets. The fixed nominal certificates on these enlarged intervals, with exact rounding allowances, each retain one fixed box and satisfy
\begin{equation}\label{eq:uniform-radii}
 r_{1/20}<0.000478,\qquad r_{1/100}<0.000472.
\end{equation}
Thus the same midpoint and radius apply to all such competitors and reports; pairwise feasible distances are below $0.000956$ and $0.000944$, respectively. The named $H_e$ specifies the observation-region center, not a prior restricting competitors to that family. Recognizing the region requires knowing that nominal data vector. This does not assert that every independently recomputed proposal $R$ is equally sharp.

A separate rational matrix with unequal diagonals, unequal root edges and nonzero exterior real parts yields one box of radius below $0.000243$ at the principal budgets $10^{-8},10^{-6}$. Exact-zero-radical and near-boundary controls retain overlapping labels when required. These finite controls check behavior beyond the displayed family; they do not establish all-class success.

\subsection{Limitations of earlier numerical decoders}
Earlier interpolation/Krylov implementations had tree errors approximately $1.47$ and $4.19$. A separate-pencil four-site decoder amplified small energy noise by about $7.57\times10^9$, had nearest-branch error $0.0075634$ at energy noise $10^{-12}$, and returned no candidates at $10^{-8}$ when a reconstructed square became nonpositive. The shared 15-minor construction gives certified enclosures for specific four-site examples and retains both branches when the data do not separate them. The earlier failures remain relevant to the numerical behavior of the all-dimensional reconstruction; the four-site certificates provide no uniform inverse bound.

\section{Formal scope and physical limits}\label{sec:verification}
The exact identification theorem is an analytic proof. The inherited Lean supplement contains three modules, 31 theorem declarations and six definitions, freshly recompiled in the scoped extension. It checks monic-pencil uniqueness against arbitrary monic competitors, a characteristic-zero polynomial derivative kernel, and the explicit complex cofactor equation with a nonzero evaluation anchor. The custom derivative is characterized coefficientwise as ordinary formal differentiation, with its product rule proved. The physical response law is outside this formal scope.

The accepted scoped extension adds ten primary modules with 60 named statements, including helper identities and regression instances, plus two audit/control modules. Its accepted scope includes the finite-sum residual identity and componentwise enclosure for arbitrary $R$; actual complex four-site chart Hermiticity, singleton/pair/root-triple determinant identities and divided real-coordinate reconstruction; all exterior signs including zero radicals; conditional filtering and cover composition; reporting-plus-fitting budgets; and chart Frobenius radius identities with the mirror-entry factor two. It does not identify an arbitrary residual vector with the physical minor vector without hypotheses. Interval multiplication is proved for nonnegative intervals, not a complete general interval arithmetic library.

The accepted clean object-only import checked axiom inventories for all 91 statements. Their union was exactly \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; no custom axiom or \texttt{sorryAx} was present. The three intended false controls, omitting the second observation budget, the negative square-root branch or the Frobenius mirror factor, were rejected by unsolved false goals. Lean 4.35.0 and the pinned Mathlib revision are recorded with source hashes and accepted build receipts in the supplement.

\paragraph{Lean coverage update.} A subsequent local Lean package verifies the finite ground-state identification theorem (Theorem~1). Under the stated reference and two-offset cyclicity conditions on the true Hamiltonian, the two exact finite ground-energy panels and signed Berry-curvature data determine it up to diagonal unitary. The noisy four-site enclosure and executable decoding are outside this selection. These checks were performed locally. No hosted verification is claimed for this coverage update.

\paragraph{Remaining formal gaps.} The full physical noisy-coverage theorem is not machine-checked. Positive-root gauge existence, spectral/minor and ground-residual bounds, mean-value contraction, ground-root ordering, Weyl bounds, the Berry identity, actual curvature enclosure and the Python interval implementation remain outside the checked scope.

The inherited polynomial interfaces do not prove the Hermitian cyclicity/coprimality bridge, strict ground motion, cofactor realization, the signed Berry formula, Chebyshev interpolation, existence of a common real anchor or Krylov realization. In particular, defining $B$ from $N$ inside Lean does not formalize recovering $B$ from measurements. Table~\ref{tab:scope} summarizes the distinct evidence levels.

\begin{table*}[tb]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.25\textwidth}p{0.23\textwidth}X@{}}
\toprule
Claim or interface & Evidence used here & Boundary\\
\midrule
Finite all-$n$ identification & Analytic proof, Sections~\ref{sec:model}--\ref{sec:proof} & Exact calibrated inputs, cyclic true reference, good offsets; no uniform conditioning.\\
Monic-pencil and cofactor algebra & Inherited three-module Lean supplement & 31 inherited statements freshly rechecked; physical and spectral bridges excluded.\\
Finite noisy-cover algebra & 60 new named Lean statements in ten primary modules & Explicit premises remain; helper identities and controls are not 60 physical theorems.\\
Local/global four-site separation & Analytic invariants and perturbation argument & Same-branch local regularity does not determine global branch membership.\\
Four-site noisy outer cover & Inclusion proof and exact-rational certificates & Norm/root-edge class only; neither retained-box feasibility nor point uniqueness.\\
Certificate implementation & Retained independent rational checks & Python integers/Fraction and SymPy exact routines trusted; not a verified interval engine.\\
Ground energy and signed response & Explicit physical input assumptions & No laboratory data, finite-rate bias budget, preparation cost or shot model.\\
\bottomrule
\end{tabularx}
\caption{Statement-level scope. A formal algebra lemma, a rational calculation and an experimental observation are different kinds of evidence. The formal supplement checks the listed statements under their explicit hypotheses, not the entire physical pipeline.}\label{tab:scope}
\end{table*}

The interval records retain rational arrays, inverse defects, all five minor-enclosure stages, signed charts, exclusions, ordered center-root intervals, gap bounds and physical radii. Nonpoint arithmetic is rounded outward to rational grids; square-root endpoints are integer-checked. The retained independent audit rechecks 45 enclosure stages, all reported exclusions and 72 center-root intervals using separate Sturm counts. These are exact-arithmetic computations with trusted Python and SymPy, not a kernel-verified implementation.

Physical use still requires known dimension, trustworthy labeled rank-one gates, absolute calibration, ground preparation and control of preparation transients, finite-speed bias, drift, temperature and decoherence. A general many-body number operator is not the rank-one $P_i$ assumed here. Work on estimation error and bounded-error quantum simulation addresses substantive measurement and model issues~\cite{GhoshEtAl,KraftEtAl}; our deterministic curvature budget is not a substitute for those analyses.

\section{Conclusion}
Finite ground energies recover monic spectral pencils, and signed ground curvature supplies the oriented cofactor information that diagonal spectra lack. Together they determine every known-dimensional cyclic-reference Hermitian matrix up to diagonal gauge. The near-dark family shows why that exact result cannot provide a uniform global inverse bound, even when local physical charts remain regular. In a separately bounded four-site class, the interval construction covers all compatible matrices and reports either conditional error radii or unresolved boxes. Its guarantee is preservation of every feasible matrix, not feasibility of a retained midpoint or a uniform inverse bound.

\section*{Data and code availability}
The research archive retains editable \LaTeX, vector figures and regeneration scripts, source-bound claim and citation maps, and the canonical derivation/certificate lineage. Figure scripts read preserved numerical arrays and distinguish computed points from analytic guides. No public repository or permanent public deposit is asserted. The exact build and evidence locations are documented in the research archive's README.

\section*{AI contribution and review status}
Generative AI contributed substantially to the underlying mathematical derivations, proof audits, code, literature comparisons and manuscript preparation. This disclosure does not imply that every contribution was independently human-verified. The listed author and affiliation follow the supplied publication record. Independent human peer review, final author approval and experimental validation are not established by the materials supporting this draft.

\appendix
\section{A direct Chebyshev zero-count proof}\label{app:chebyshev}
For completeness, suppose smooth functions $f_0,\ldots,f_d$ have nonzero prefix Wronskians on an interval. In particular $f_0$ never vanishes. Put $g_k=(f_{k+1}/f_0)'$ for $0\le k<d$. The same common-factor and first-column operations used in \eqref{eq:wronskian} give
\begin{equation}
 \Wron(g_0,\ldots,g_{k-1})=
 \frac{\Wron(f_0,\ldots,f_k)}{f_0^{k+1}}.
\end{equation}
These Wronskians are nonzero. Inductively, every nonzero combination of the $d$ functions $g_k$ has at most $d-1$ distinct zeros. If a nonzero $f=\sum_{k=0}^dc_kf_k$ had $d+1$ distinct zeros, then $f/f_0$ would have the same zeros and its derivative at least $d$ by Rolle's theorem. If a coefficient $c_k$ with $k\ge1$ is nonzero, this contradicts the inductive bound. Otherwise $f=c_0f_0$ has no zeros. This proves the distinct-node criterion needed here on any compact subinterval containing the proposed nodes. The multiplicity-strengthened version is the classical extended complete Chebyshev statement~\cite{NovaesTorregrosa}.

\section{Four-site static coordinates from star polynomials}\label{app:minors}
Write $D=z^4-Tz^3+\cdots$ and $p_i=z^3-T_iz^2+S_iz-C_i$. Then $d_i=T-T_i$. For $\{i,j,k\}=\{1,2,3\}$, the exterior pair minor is $m_{ij}=p_{0k}(0)$. Let
\begin{equation}
 A_1=S_1-m_{23},\quad A_2=S_2-m_{13},\quad A_3=S_3-m_{12}.
\end{equation}
The root pair minors are
\begin{equation}
\begin{aligned}
 m_{01}&=(A_2+A_3-A_1)/2,\\
 m_{02}&=(A_1+A_3-A_2)/2,\\
 m_{03}&=(A_1+A_2-A_3)/2.
\end{aligned}
\end{equation}
The triple deleting $i$ is $C_i=-p_i(0)$, and the full minor is $D(0)$. Thus all 15 nonempty principal minors follow from six finite-ground pencils, without a principal-minor measurement oracle. The argument also applies to any same-energy competitor because Lemma~\ref{lem:pencil} identifies its monic coefficients.

For the local rank statement, order the outputs as singleton minors, lexicographic pair minors, then root triples, and use coordinates \eqref{eq:coordinates}. After eliminating diagonal increments, pair minors fix the three positive root magnitudes and, at $u=v=w=0$, the three nonzero exterior imaginary increments. Root triples then fix $u,v,w$ with diagonal multipliers $2ab,2ac,2bc$. The determinant in this order is $-512g^3t^9$ at $H_0(t,g)$. The weaker selected-coefficient Jacobian determinant $-4608g^5t^7(t^2-g^2)^2$ is another retained check, not an intrinsic requirement $t^2\ne g^2$ for the local static rank. The main family fixes $t=1,g=1/2$ to keep its baseline spectrum simple.

\section{Fixed local inverse neighborhoods}\label{app:local}
Normalize each off-diagonal coordinate basis matrix by $1/\sqrt2$ so Euclidean parameter distance equals the slice Frobenius distance. For the fixed small 42-energy design, let $g_0$ be its minimum ground gap at $H_0$, and $\sigma_0=\sigma_{\min}(D\obs(H_0))$. Both are strictly positive by the analytic argument, not by a floating rank test. In a radius-$R$ parameter ball, Weyl gives gaps at least $g_0-2R$. The energy Hessian has bilinear operator norm at most $2/(g_0-2R)$, so the vector Jacobian has Lipschitz bound
\begin{equation}
 L=\frac{2\sqrt{42}}{g_0-2R}.
\end{equation}
Choose
\begin{equation}\label{eq:local-radius}
 R\le\min\left\{\frac14,\frac{g_0}{4},
                    \frac{\sigma_0g_0}{8\sqrt{42}}\right\}.
\end{equation}
Then $LR\le\sigma_0/2$, the root-positive chart remains valid, and for two parameters $\theta,\phi$ in the same ball,
\begin{equation}\label{eq:local-lower}
 \norm{\obs(\theta)-\obs(\phi)}_2
       \ge\frac{\sigma_0}{2}\norm{\theta-\phi}_2.
\end{equation}
Indeed integrate the Jacobian along the segment and subtract the \emph{fixed center Jacobian}; the remainder is at most $LR\norm{\theta-\phi}_2$. Integrating only pointwise singular-value lower bounds would not prove this inequality. If fit and truth both lie in that ball and the fit residual is no larger than truth's, then
\begin{equation}
 \norm{H_{\rm fit}-H_{\rm true}}_F\le
                4\norm{\text{energy error}}_2/\sigma_0.
\end{equation}
Conjugation reflects imaginary coordinates orthogonally and preserves the energy map, so the conjugate ball has the same constants. These are same-branch conditions. A residual test does not establish membership in either ball.

The retained numerical estimates are $\sigma_0\approx1.11581390708\times10^{-6}$ for the small design and $\sigma_0\approx1.03622426082\times10^{-3}$ for the moderate design \eqref{eq:design}. They are high-precision diagnostics, not interval-certified numerical lower bounds. The analytic rank argument proves positivity for both designs independently of these decimals. The radius and error estimates above are stated for the fixed small design only. Applying the same argument to the moderate design requires that design's own gap and Jacobian constants; no certified numerical values for those constants are supplied here.

\section{Exact near-dark asymptotics}\label{app:asymptotic}
At $t=1,g=1/2$ the Krylov matrix is
\begin{equation}
 K_\varepsilon=
 \begin{pmatrix}
 1&0&3&\varepsilon\\
 0&1&\varepsilon&3+\varepsilon^2\\
 0&1&0&3-\ii\varepsilon/2\\
 0&1&0&3+\ii\varepsilon/2
 \end{pmatrix}.
\end{equation}
The nonzero singular values of $K_0$ are $\sqrt{30},\sqrt{10}$. Its right-null orthonormal columns can be chosen as $(-3,0,1,0)^{\top}/\sqrt{10}$ and $(0,-3,0,1)^{\top}/\sqrt{10}$. If $R_0$ collects them and $P_{\rm dark}$ projects onto the exterior sum-zero plane, direct multiplication gives
\begin{equation}
 R_0^*K_0'^*P_{\rm dark}K_0'R_0=\diag(1/15,1/20).
\end{equation}
Block elimination around the rank-two part reduces the null block to $\varepsilon P_{\rm dark}K_0'R_0+O(\varepsilon^2)$. Thus the two small singular values have slopes $1/\sqrt{15}$ and $1/\sqrt{20}$, proving \eqref{eq:krylov-asymptotic}. The determinant alone would not establish those slopes.

At zero gate,
\begin{equation}
\begin{aligned}
 D_\varepsilon(z)&=z^4-\varepsilon z^3-\tfrac{15}{4}z^2
                   +\tfrac{9\varepsilon}{4}z+\tfrac94,\\
 B_2(z)&=-\tfrac\varepsilon2(2z-\varepsilon).
\end{aligned}
\end{equation}
At its ground root $E_\varepsilon$, \eqref{eq:curvature} becomes
\begin{equation}
 F_{02}=\frac{\varepsilon[16E_\varepsilon^3-18\varepsilon E_\varepsilon^2
                         +6\varepsilon^2E_\varepsilon+3\varepsilon]}
                        {2D_\varepsilon'(E_\varepsilon)^3}.
\end{equation}
Using $E_0=-\sqrt3$ in this formula gives
\begin{equation}
 \left.\frac{d}{d\varepsilon}F_{02}(H_\varepsilon;0,0)\right|_{\varepsilon=0}
 =\frac{64}{729}.
\end{equation}
This is the curvature derivative; the ground-energy derivative is $E'_0=1/6$. Conjugation reverses the curvature's sign. For $|\varepsilon|\le1/20$, $E_\varepsilon\in(-2,-3/2)$; the bracket is negative and $D_\varepsilon'(E_\varepsilon)<0$. Hence $F_{02}$ has the sign of $\varepsilon$ for nonzero $\varepsilon$ in this interval. Under exact energies this one curvature selects between the two enumerated static classes. That exact-fiber statement alone does not cover competitors whose energies are merely close; Section~\ref{sec:noisy} supplies the separate outer-coverage argument.

\section{Certificate arithmetic}\label{app:reproduction}
The matrix proposal uses high-precision arithmetic only to suggest rational $R$. All accepted inverse-defect payments and intervals use exact rational arithmetic. Nonpoint results are rounded outward to denominator $10^{40}$ to control growth. Square roots use integer square roots at scale $10^{30}$ followed by an exact upward check. Exact point arithmetic remains rational. The independent retained checker reconstructs symbolic determinants and verifies root intervals by Sturm counts, separately from the generator's root-isolation call.

For a quadratic row cofactor $N=a+\ii b$, with real coefficient polynomials $a,b$, the phase polynomial is $B=ab'-ba'$. If coefficients are indexed from degree zero, its coefficients are
\begin{equation}
\begin{aligned}
 B_0&=a_0b_1-b_0a_1,\\
 B_1&=2(a_0b_2-b_0a_2),\\
 B_2&=a_1b_2-b_1a_2.
\end{aligned}
\end{equation}
These expressions are interval-evaluated over the full candidate box before the curvature filter. No cofactor nonvanishing condition is needed for the physical identity; only a simple actual ground and the safe denominator enclosure are required to perform the division.

The source package records nine principal certificate cases, their exact arrays and independent checks. Figure~\ref{fig:collision} is regenerated directly from retained numerical records; its analytic guides use the proved constants, and no interpolation is presented as new data. Building the PDF requires the supplied \LaTeX\ source and standard packages or the bundled font support. The build log and page-review receipt distinguish successful typesetting from scientific validation.

\setlength{\bibsep}{3pt plus 1pt minus 1pt}
\bibliographystyle{unsrtnat}
\bibliography{references}

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}